\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[unicode,colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=blue]{hyperref}
\hypersetup{pdftitle={Two nonisomorphic totally real fields with isometric log-unit lattices},
  pdfauthor={Willy Nilsson},
  pdfsubject={Number fields, full log-unit lattice isometry and formal verification},
  pdfkeywords={number theory, units, lattices, regulators, Lean}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newtheorem{proposition}[theorem]{Proposition}

\author{Willy Nilsson\\[3pt]\small Independent researcher}
\date{14 December 2026 \quad $\cdot$ \quad Version 1.5 submission draft}

\newcommand{\Q}{\mathbb Q}

\newcommand{\calO}{\mathcal O}

\newcommand{\mone}{\mathbf 1}

\newcommand{\U}{\mathcal U}

\title{\vspace{-6mm}Two nonisomorphic totally real fields\\with isometric log-unit lattices}
\begin{document}
\maketitle
\begin{abstract}
We construct two totally real fields of degree twelve with isometric log-unit
lattices. They are nonisomorphic, which disproves a conjecture of Cruz.
Both are biquadratic over the real cubic subfield of the seventh cyclotomic
field. We match three pairs of relative unit lattices by different field
isomorphisms. A small certificate over finite fields shows that the orthogonal
sums are the full lattices. The construction uses no transcendence hypothesis.
In compatible embedding coordinates, the isometry is given by an explicit
rational orthogonal matrix of order three. Lean verifies the counterexample,
the exact matrix formula and its order, and equality of the two regulators.
\end{abstract}

For a totally real number field $K$ write
\[
  \Lambda_K=\big\{(\log|\tau(u)|)_{\tau:K\hookrightarrow\R}:
                         u\in\calO_K^\times\big\},
\]
with the Euclidean metric. Cruz conjectured that the isometry class of
$\Lambda_K$ determines $K$ \cite[question 2 and the paragraph after
Corollary C, pp.~2--3]{Cruz}. An isometry here gives bases with equal
Gram matrices, precisely as in \cite[Definition 3.3]{Cruz}.

Put $\theta=2\cos(2\pi/7)$ and $F=\Q(\theta)$. Write $\theta_i=\sigma^i\theta$,
where $\sigma(\theta)=\theta^2-2$ and $i\in\Z/3\Z$. Set
\[
 B_i=(3+\theta_i)(4+\theta_i),\qquad a_i=B_iB_{i+1},\qquad
 (d_0,d_1,d_2)=(3,29,87).
\]

\begin{theorem}\label{main}
The two fields
\[
   K_+=F(\sqrt{3a_0},\sqrt{29a_1}),\qquad
   K_-=F(\sqrt{3a_0},\sqrt{29a_2})
\]
are totally real of degree twelve. They are nonisomorphic and their log-unit
lattices are isometric.
\end{theorem}
\begin{corollary}
The displayed fields have the same Dedekind zeta function, regulator and
class number.
\end{corollary}

The construction has a geometric explanation. Restricting the twelve
embeddings to $F$ partitions the coordinates into three groups of four.
In each group, the four sign patterns of the square roots give four
orthogonal directions. We permute the three groups differently in each
direction. This preserves lengths. The problem is to preserve the
\emph{integral} lattice. The certificate below rules out all possible
extra cosets, including those of order two.

\paragraph{Context and method.}
Bosma and de Smit classify the nineteen Gassmann triples of degree at
most fifteen; six have degree twelve \cite[Theorem~3]{BdS}. These triples
describe the Galois configurations of nonisomorphic arithmetically
equivalent fields. Their Theorem~1 also bounds the possible class-number
quotients. The additional task here is to identify the full Euclidean
\emph{integral} log-unit lattices of the displayed pair.

De Smit derives unit-index formulas for Brauer--Kuroda class-number
relations from homomorphisms of permutation modules \cite[\S\S1--2]{dS}.
Our subgroup $H$ below uses base units and relative norm kernels modulo
signs. We prove $4\U_K\subset H$ directly and certify $H=\U_K$ by
residue characters; this proves the required integral saturation.

Cruz's separate Theorem~D assumes the weak Schanuel conjecture and
concerns real Galois extensions of $\Q$ of degree greater than three:
their log-unit lattices are similar if and only if the fields are
isomorphic \cite[Theorem~D]{Cruz}. Our non-Galois pair settles the general
isometry conjecture above and is compatible with that theorem and
with the equal-invariant conclusion of his conditional Corollary~C.
The question arose while studying the regulator results in \cite{OAI};
our proof below is independent of them. PARI/GP aided the search for units \cite{PARI}.
All data for a direct proof are printed here.

\section{The fields}

The minimal polynomial of $\theta$ is
$f(X)=X^3+X^2-2X-1$. Indeed the cyclotomic relation gives $f(\theta)=0$,
and $f$ has no rational root. The three roots are the $\theta_i$. They all
lie in $(-2,2)$, so every $B_i$ is totally positive. Their product is
$(-f(-3))(-f(-4))=13\cdot41=533$. Thus, for $\epsilon=\pm1$,
\[
 s_j=\sqrt{d_j a_{\epsilon j}},\qquad
 s_0s_1s_2=87\cdot533,\qquad
 E_{\epsilon,j}=F(s_j)\subset K_\epsilon.
\]
We take positive square roots at the indicated real embedding and suppress
$\epsilon$ in $s_j$.

Here is a local check of the degrees and nonisomorphism. If $x$ is a
simple root of $f$ modulo an odd prime $p$, it gives an embedding
$F\hookrightarrow\Q_p$ by Hensel's lemma. Each nonzero square residue
of a radicand permits either lift of its square root, and a nonsquare residue
prevents a lift. In the table, a star marks a nonsquare. Each $x$ is simple.
\[
\begin{array}{rr|rrr|rrr}
 p& x & 3a_0 & 3a_1 & 3a_2 & 29a_0 & 29a_1 & 29a_2\\\midrule
 43&8&39^*&17&25&33^*&21&41\\
 71&4&4&7^*&63^*&15&44^*&41^*\\
 97&41&4&23^*&52^*&71^*&93&50\\
 113&79&95&5^*&77&52&86^*&104
\end{array}
\]
The first row proves that $3a_0$ is nonsquare in $F$. The second embeds
$F(s_0)$ into $\Q_{71}$ but neither second radical can occur there.
Both degrees are therefore twelve. The four sign choices over each real
embedding give total reality. Over $F$ the Galois group is the Klein
four group, with the three quadratic subfields $E_{\epsilon,j}$.

Suppose $\psi:K_+\to K_-$ were an isomorphism. Its value at $\theta$
is one of $\theta_0,\theta_1,\theta_2$. Embed $K_-$ into $\Q_{97}$
using row three. Since $\psi(s_0)^2=3\psi(a_0)$, the starred entries in
that row force $\psi(\theta)=\theta_0$. With row four we can embed $K_-$
into $\Q_{113}$, but then $\psi(\sqrt{29a_1})^2=29a_1$ is impossible.
Row three embeds both fields into $\Q_{97}$ and excludes the conjugate
$\sqrt{3a_1}$ from both, so neither field is normal over $\Q$.

For each fixed $j$, the map $\sigma^{-2j}$ on $F$ extends to an isomorphism
$E_{+,j}\to E_{-,j}$ by matching the displayed radicals. The identity
\begin{equation}\label{zeta}
  \zeta_{K_\epsilon}\zeta_F^2=\prod_{j=0}^2\zeta_{E_{\epsilon,j}}
\end{equation}
follows by counting the four characters of the Klein group. The sum of
the three quadratic permutation characters is the regular character plus
two trivial characters. Artin formalism over $F$ gives the identity,
including the ramified factors. The two zeta functions agree.

\section{When the orthogonal sum is integral}

In a totally real field $M$, write $\U_M=\calO_M^\times/\{\pm1\}$
additively. Logarithms identify this group with $\Lambda_M$. For a
totally real biquadratic extension $K/F$ denote the quadratic subfields
by $E_j$ and set
\[
  W_j=\ker(N_{E_j/F}:\U_{E_j}\longrightarrow\U_F).
\]
In particular a unit of relative norm $-1$ belongs to $W_j$.

\begin{lemma}\label{split}
The subgroup $H=\U_F+W_0+W_1+W_2$ of $\U_K$ is an orthogonal direct
sum, and $4\U_K\subset H$. If the images of $[K:\Q]-1$ elements of $H$
are independent in $\U_K/2\U_K$, then $H=\U_K$.
\end{lemma}

\begin{proof}
The Klein group acts by permuting log coordinates. The four summands
transform by its four distinct real characters. Indeed, the nontrivial
automorphism $\rho_j$ of $E_j/F$ acts by $-1$ on $W_j$.
Thus any two different summands are orthogonal. For $v\in\U_K$,
\begin{equation}\label{norms}
 4v=N_{K/F}v+\sum_{j=0}^2(1-\rho_j)N_{K/E_j}v .
\end{equation}
To check this, $(1-\rho_j)N_{K/E_j}=2N_{K/E_j}-N_{K/F}$,
and the three order-two subgroups together count the identity three
times and each other element once. Each difference in \eqref{norms}
has trivial relative norm. Dirichlet's unit theorem gives the rank
$[K:\Q]-1$. Independence therefore gives
$\U_K=H+2\U_K=H+4\U_K=H$.
\end{proof}

When $H=\U_K$ for each sign, the isometry in Theorem~\ref{main} follows.
Use the identity on $\U_F$ and the three separate isomorphisms of
$E_{+,j}$ with $E_{-,j}$ on the three kernels. Each respects the relative
norm up to its automorphism of $F$. An inner product computed in $F$
is multiplied by four in $K_\epsilon$, and one computed in $E_{\epsilon,j}$
by two, since each embedding occurs with that multiplicity. These factors
are the same on both sides. By orthogonality the direct sum is an isometry.
The covolume is $\sqrt{12}$ times the regulator in each field.

The formal regulator comparison uses an equivalent determinant argument.
For eleven units $u_1,\ldots,u_{11}$, let $A(u)$ have first row
$\mone^t$ and subsequent rows the transposes of their log vectors.
Then $|\det A(u)|$ is twelve times the regulator of the family.
If $y_i=Tx_i$ and $T\mone=\mone$, then $A(v)=A(u)T^t$.
The orthogonal map therefore preserves this absolute determinant.
For a family independent modulo signs, its regulator is a positive
integer multiple of the field regulator: the integer is the index
of the subgroup generated by the units and the torsion. Transporting
a fundamental family in each direction gives both inequalities
$R_{K_-}\leq R_{K_+}$ and $R_{K_+}\leq R_{K_-}$.

Equality of class numbers now follows from \eqref{zeta} and the analytic class number
formula, since arithmetic equivalence also gives equal discriminants and
the roots of unity on both sides are $\pm1$.

\section{The certificate}

For an integer triple $P=(p_0,p_1,p_2)$ let
$P(T)=p_0+p_1T+p_2T^2$. Begin with $\theta_0,\theta_1$, which
are units by the constant term of $f$. In each of the following nine rows put
\[
  \eta=\frac{A(\theta_{\epsilon j})+C(\theta_{\epsilon j})s_j}{2},
  \qquad d=d_j .
\]
The rightmost entry is the relative norm. Negative norms matter here.
\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{r r@{\quad}r@{\quad}r}
\toprule
$d$& $A$ & $C$ & $n$\\\midrule
3 & $(2378,3372,-4236)$ & $(172,256,-316)$ & $1$\\
 & $(73390,-18132,-32664)$ & $(8664,-2140,-3856)$ & $1$\\
 & $(788,1224,-312)$ & $(34,-2,-68)$ & $1$\\[2pt]
29 & $(451,1238,498)$ & $(5,15,8)$ & $-1$\\
 & $(6164,8836,-11044)$ & $(150,214,-268)$ & $-1$\\
 & $(59181,-14614,-26338)$ & $(2247,-555,-1000)$ & $1$\\[2pt]
87 & $(209266,89088,-206016)$ & $(3928,1000,-3328)$ & $1$\\
 & $(2469635884,-5080494108,-3579703392)$ & $(97334002,9651846,-24625352)$ & $1$\\
 & $(2945950585336,8255867178024,3674371304448)$ & $(22193396010,62217327478,27692919564)$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
To verify all nine rows it suffices to reduce
\begin{equation}\label{unit}
   A(T)^2-d(47+71T+43T^2)C(T)^2\equiv 4n\pmod{f(T)}.
\end{equation}
Indeed, $a_0=47+71\theta+43\theta^2$. One can multiply triples by
using $T^3=1+2T-T^2$ and $T^4=-1-T+3T^2$.
Thus $\eta$ solves the monic equation $Y^2-A(\theta_{\epsilon j})Y+n=0$
over $\calO_F$ and its inverse is integral. This verifies membership in
$W_j$, without choosing fundamental units in any of the fields.

We now give the independent square tests. A row $(p,x,r,s,t)$ specifies
a reduction of $(\theta,s_0,s_1,s_2)$ to $(x,r,s,t)$ modulo $p$.
Compute $x_0=x$, $x_{i+1}=x_i^2-2$ and use $x_i$ in place of $\theta_i$.
The checks are
\[
 f(x)=0,\quad f'(x)\ne0,\quad
 (r^2,s^2,t^2)=(3a_0,29a_\epsilon,87a_{-\epsilon}),\qquad
 rst=87\cdot533\quad\text{in }\mathbb F_p .
\]
Each $p$ is prime, $p\equiv1\bmod4$, and $rst\ne0$. As above we
lift the first two radicals. The product condition gives exactly the
indicated reduction of the third. This last check avoids any choice
of incompatible signs.

Read the columns as $\theta_0,\theta_1$ and the nine units in order.
A bit is $0$ for a square and $1$ for a nonsquare. It is obtained by
raising the reduction to $(p-1)/2$ and reading $+1,-1$ respectively.
A global unit is a $p$-adic unit under the lifted embedding. Since $-1$
is a square in every listed residue field, the bit is a linear functional
on $\U_{K_\epsilon}/2\U_{K_\epsilon}$.

\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{rrrrrl@{\qquad}rrrrrl}
\toprule
\multicolumn{6}{c}{$K_+$}&\multicolumn{6}{c}{$K_-$}\\
\cmidrule(r){1-6}\cmidrule(l){7-12}
$p$&$x$&$r$&$s$&$t$&bits& $p$&$x$&$r$&$s$&$t$&bits\\\midrule
97&41&2&44&21&\texttt{11011101011} & 97&41&2&27&45&\texttt{11011010100}\\
113&9&23&39&91&\texttt{01111100101} & 113&79&35&45&91&\texttt{11110101101}\\
197&158&41&25&61&\texttt{01010111000} & 197&95&51&25&22&\texttt{10101111001}\\
337&143&87&152&223&\texttt{10010000110} & 281&47&25&132&117&\texttt{11110001010}\\
421&116&198&96&295&\texttt{11010100001} & 337&143&87&25&237&\texttt{10010100010}\\
433&425&199&38&179&\texttt{01010111001} & 421&116&198&161&53&\texttt{11010011111}\\
461&434&29&131&343&\texttt{10010011010} & 433&425&199&12&206&\texttt{01010010100}\\
617&346&154&43&235&\texttt{10000110011} & 461&266&63&108&118&\texttt{01110010010}\\
701&388&245&231&463&\texttt{00000001010} & 617&16&67&62&235&\texttt{01000001011}\\
757&294&319&337&358&\texttt{11001100100} & 701&485&93&231&172&\texttt{00100001100}\\
797&100&261&292&491&\texttt{01010001010} & 769&594&104&194&90&\texttt{11000010100}\\
\bottomrule
\end{tabular}
\end{center}
Both bit matrices have rank eleven over $\mathbb F_2$. Here is a compact
integer certificate: in the printed row order their determinants are
\[
               \det M_+=5,\qquad \det M_-=-23.
\]
Oddness proves invertibility after reduction modulo two. These determinants
concern the character matrices, not a basis of the unit lattice or its
regulator. For another way to reproduce the rank calculation, interpret
each string as a binary integer
with the first bit most significant. Keep one row per highest set bit.
For each incoming row, while its highest bit is occupied, take the
exclusive-or with that stored row. Store the result if nonzero.
The successive highest set bits, numbered from zero on the right, are
\[
\begin{aligned}
 K_+ &: \quad 10,9,8,7,6,0,4,5,3,2,1,\\
 K_- &: \quad 10,8,9,5,7,6,3,4,1,0,2.
\end{aligned}
\]
All eleven positions occur on each side. Thus the hypothesis of
Lemma~\ref{split} holds twice. This proves Theorem~\ref{main}. \hfill$\square$

\paragraph{An explicit rational orthogonal map.}
Index an embedding by $i,\alpha,\beta$, where $\theta$ goes to
$\theta_i$ and $s_0,s_1$ have signs $\alpha,\beta$. Order each block by
$(\alpha,\beta)=(+,+),(+,-),(-,+),(-,-)$, and put
\[
\begin{aligned}
 v_0&=(1,1,1,1)^t,& v_\alpha&=(1,1,-1,-1)^t,\\
 v_\beta&=(1,-1,1,-1)^t,&v_{\alpha\beta}&=(1,-1,-1,1)^t.
\end{aligned}
\]
Define the orthogonal projections
\[
 A=\tfrac14(v_0v_0^t+v_\alpha v_\alpha^t),\qquad
 B=\tfrac14v_\beta v_\beta^t,\qquad
 C=\tfrac14v_{\alpha\beta}v_{\alpha\beta}^t.
\]
Let $S$ act on the three cubic places by $(Sx)_i=x_{i+1}$, with indices
modulo three.

\begin{proposition}\label{explicitmap}
In these coordinates the matrix
\begin{equation}\label{rationalmap}
                 T=I_3\otimes A+S\otimes B+S^2\otimes C
\end{equation}
maps $\Lambda_{K_+}$ onto $\Lambda_{K_-}$. Its entries lie in
$\tfrac14\Z$, it is orthogonal, it fixes the all-ones vector, and
it has order exactly three as a matrix on $\R^{12}$.
\end{proposition}
\begin{proof}
The three projections are pairwise orthogonal and sum to $I_4$.
Since $S^tS=I_3$ and $S^3=I_3$, equation~\eqref{rationalmap} gives
$T^tT=I_{12}$ and $T^3=I_{12}$. On the beta character space it acts
by the nontrivial three-cycle $S$, so its order is exactly three.
The constant character is fixed, in particular the all-ones vector.

Write $\tau_{\epsilon,i,\alpha,\beta}$ for the indicated embedding of
$K_\epsilon$, and $s_{\epsilon,j}$ for its displayed $j$th radical.
Let $\chi_0=\alpha$, $\chi_1=\beta$, and $\chi_2=\alpha\beta$.
The isomorphism $\varphi_j:E_{+,j}\to E_{-,j}$ restricts to
$\sigma^{-2j}$ on $F$ and sends $s_{+,j}$ to $s_{-,j}$. Its precise
effect on embeddings is
\begin{equation}\label{embeddingmatch}
 \bigl(\tau_{-,i,\alpha,\beta}|_{E_{-,j}}\bigr)\circ\varphi_j
 =\tau_{+,i-2j,\alpha,\beta}|_{E_{+,j}}
 =\tau_{+,i+j,\alpha,\beta}|_{E_{+,j}}.
\end{equation}
Indeed, both sides send $\theta$ to $\theta_{i-2j}$ and $s_{+,j}$ to
$\chi_j\sqrt{d_j a_{i-j}}$, with the positive real square root.
Agreement on these generators proves the equality on the entire
quadratic field. In particular, for any unit $u=a+b s_{+,j}$ with
$a,b\in F$, the map also changes its coefficients to
$\sigma^{-2j}a,\sigma^{-2j}b$. Thus
\[
 \log|\tau_{-,i,\alpha,\beta}(\varphi_j(u))|
 =\log|\tau_{+,i+j,\alpha,\beta}(u)|.
\]

The normalized signed sums with weights $1,\alpha,\beta,\alpha\beta$
give orthogonal character coordinates. A base unit contributes only
to the constant character. A unit in $W_j$ contributes only to
$\chi_j$: its two conjugate values over $F$ have product $\pm1$, so
their absolute logarithms are opposite. Equation~\eqref{embeddingmatch}
therefore shifts its whole character profile by $S^j$, including for
arbitrary relative units, not only the nine certificate witnesses.
The constant and alpha characters are fixed, the beta character uses
$S$, and the alpha-beta character uses $S^2$. This gives
\eqref{rationalmap} on the four summands. Lemma~\ref{split} and the
certificate show that these are the full lattices.
\end{proof}

\section{A formal proof of the counterexample}

The file \texttt{IsometryTarget.lean} states
\texttt{degree\_twelve\_counterexample} directly in Mathlib's notation.
It asks for two number fields of degree twelve, both totally real, with
no ring equivalence, and a real linear isometric equivalence between the
Euclidean spaces indexed by their complex embeddings. This map must send
the range of $u\mapsto(\log\|\tau(u)\|)_\tau$ on \emph{all} units of the
first field exactly onto the corresponding range for the second.
Total reality identifies this metric with the one in Theorem~\ref{main}.
The final statement is existential. The proof constructs the displayed
towers internally.

The extended closed target in \texttt{ExplicitTarget.lean} retains these
conclusions and supplies embedding enumerations in which the ambient map
is exactly the real cast of \eqref{rationalmap}. It also proves equality
of \texttt{NumberField.Units.regulator} for the constructed fields.
A separate closed matrix certificate proves orthogonality, exact order
three, preservation of the constant vector and the denominator-four formula.

Here are two details of the formal argument. First, the cubic generator
can be any of the three roots, as a simultaneous cyclic relabeling leaves
the construction unchanged. Lean obtains one by the intermediate value
theorem. The extensions are built from the quotient by $f$ followed by
two quadratic algebras. The local argument in Section~1 proves that they
are fields and excludes every homomorphism in the indicated direction.

Second, the proof uses the coordinate transformation directly. Denote by
$\chi_j$ the three nonconstant weights from the end of Section~3. For
$x\in K_\epsilon^\times$, let $P_{j,+}$ and $P_{j,-}$ at each cubic place
be the two products of its images for which $\chi_j$ is $+1$ and $-1$,
respectively. These are conjugate values of $N_{K_\epsilon/E_{\epsilon,j}}x$.
If $x$ is a unit, their quotient gives the $j$th difference in
\eqref{norms}. To transfer it, expand
\[
 x=(A+B s_0)+(C+D s_0)s_1,\qquad A,B,C,D\in F.
\]
For example, the two products for $\chi_2=\alpha\beta$ are
\[
 A^2+D^2s_0^2s_1^2-B^2s_0^2-C^2s_1^2
       \ \pm\ 2(AD-BC)s_0s_1 .
\]
Here $s_0s_1=B_1s_2$ for the plus field and $B_0s_2$ for the minus
field, using the positive real branches. Thus these products can be
evaluated in the other field after the appropriate shift of the cubic
place. The other two cases follow by pairing opposite values of one sign.
Integrality of each product and its inverse transfers by the matching
embeddings. Together with the full norm this realizes four times every
log vector on the other side. The two invertible bit matrices then
remove the factor four using Dirichlet's theorem. Lean checks the table
entries by kernel reduction and verifies explicit binary inverses.

\paragraph{Reproduction.}
Run \texttt{bash replay.sh} in a fresh copy of the
\href{https://github.com/WillyNilsson/isometric-unit-lattices-lean}{public proof repository}.
It pins Lean 4.34.1 and the Mathlib revision in \texttt{lake-manifest.json}.
The default target, \texttt{ExplicitTarget}, includes the original
counterexample and adds the exact rational matrix identities in
Proposition~\ref{explicitmap}, their equality with the full-unit-lattice
matching, and equality of the actual Mathlib regulators.
The closed declarations use only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The replay audits
216 named theorems and runs a fresh kernel check of the target and its imports.
Dedekind zeta function and class-number equality retain their written
proofs; they are not conclusions of the Lean targets.

For all finite checks run \texttt{python3 -I -S -B verify\_submission.py}.
The root \texttt{certxiv.json} selects this portable entry point. It checks
the submitted source hashes and the original source audit, runs
\texttt{verify.py}, compares the manuscript, Python and Lean tables, and
runs the independently implemented \texttt{independent\_check.py}.
The original verifier exhausts all $2^{11}-1$ nonempty column products
for each sign. The independent checker uses generic polynomial division,
direct finite square sets and integer determinants, then checks the
rational matrix and all twelve character-basis vectors.
\texttt{orthogonal\_map.json} records its complete integer numerator and
denominator four. These finite checks complement the separate formal
replay. No computed class group, regulator or conjectural bound is used.

\paragraph{Methodology and AI contribution disclosure.}
Willy Nilsson directed the project. \mbox{ChatGPT/Codex} did the mathematical
research, computation, formalization in Lean with Mathlib, and writing.
Version 1.2 added ChatGPT's independent certificate audit, exact matrix
description and portable submission replay. Version 1.3 adds the Lean
proof of the exact matrix formula, its order and full-lattice action,
and the regulator comparison. The original eighteen Lean modules
remain unchanged; six new modules extend their conclusions.
Version 1.4 clarifies the embedding equality and historical context;
all 24 Lean modules and all 31 proof/build inputs are unchanged from
version 1.3. This version 1.5 submission draft updates typography, author-field formatting,
publication history and the verification account; its mathematical statements,
proofs and certificate data are unchanged. No human expert proof verification
is claimed.

\paragraph{Recorded verification and prior publication.}
The local version 1.3 full fresh kernel replay passed, including the
216-declaration axiom audit. Separately, certXiv recorded TCB-0 for
\href{https://certxiv.org/abs/certxiv:2612.00070v1}{certxiv:2612.00070v1}
at repository commit \texttt{f1600f35d675}, in Lean replay job
\texttt{job-b9173f8a9251}. That venue run built and checked all 24 local
modules; its log does not claim the local \texttt{--fresh} mode.

On 14 December 2026 the public venue record listed
\href{https://certxiv.org/abs/certxiv:2612.00070v2}{certxiv:2612.00070v2},
revised on 13 December, with TCB-0 and 15 of 15 registered declarations
checked in job \texttt{job-3dbdb9298b09}. Its source commit is
\texttt{89eecfe158161}. The manuscript source in that record is exactly
the version 1.4 source preserved in the proof repository. All 31 proof/build
inputs, including all 24 Lean modules, are byte-identical between the
version 1.3 source, that version 1.4 source and the 14 December preparation
baseline \texttt{19a75b2da075}.

This draft is an editorial adaptation of that published certXiv article, whose venue record
specifies the \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}
license. The prior editions remain available. The new preparation reran
the finite checks and rebuilt the manuscript with pdfLaTeX; it did not
perform a new Lean kernel replay. The recorded machine checks certify
formal declarations, not novelty, the prose-to-formal correspondence or
independent human expert review.


\begin{thebibliography}{9}
\bibitem{BdS} W.~Bosma and B.~de Smit, \emph{On arithmetically equivalent
number fields of small degree}, ANTS V, LNCS \textbf{2369}, Springer,
2002, 67--79, especially Theorem~3,
\href{https://doi.org/10.1007/3-540-45455-1_6}{doi:10.1007/3-540-45455-1\_6}.
\bibitem{Cruz} J.~Cruz, \emph{Classification of totally real number fields
via their zeta function, regulator, and log-unit lattice}, 2025,
\href{https://arxiv.org/abs/2512.03432v2}{arXiv:2512.03432v2}.
\bibitem{dS} B.~de Smit, \emph{Brauer--Kuroda relations for $S$-class
numbers}, Acta Arith. \textbf{98} (2001), 133--146,
\href{https://doi.org/10.4064/aa98-2-3}{doi:10.4064/aa98-2-3}.
\bibitem{OAI} OpenAI, \emph{The conjectures of Leopoldt and Gross--Kuz'min},
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-conjectures-of-Leopoldt-and-Gross-Kuzmin-December-11-2026/paper.pdf}{12 December 2026 release}.
\bibitem{PARI} The PARI Group, \emph{PARI/GP}, version 2.17.2,
\href{https://pari.math.u-bordeaux.fr/}{Université de Bordeaux}.
\end{thebibliography}
\end{document}